\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\pdftrailerid{}
\hypersetup{pdfauthor={Peter Graham},pdftitle={A commutative idempotent binary polymorphism suffices for totally symmetric polymorphisms on finite oriented trees}}
\newtheorem{theorem}{Theorem}
\newcommand{\lo}{\ell}
\title{A commutative idempotent binary polymorphism suffices for totally symmetric polymorphisms on finite oriented trees}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 28, 2026}

\begin{document}
\maketitle
\begin{abstract}
Every finite oriented tree with a commutative idempotent binary polymorphism has totally symmetric idempotent polymorphisms of every positive arity. This settles the finite case of a question from the Toronto workshop on algebra and constraint satisfaction. One map on nonempty vertex sets induces these operations in every positive arity. We construct it by adapting Bulín's rooting argument to control walks in a tree of vertex classes. Lean verifies the main theorem.

This work has not yet been reviewed by experts. The proof, Lean formalization, computations, code, independent checks and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}
On a finite oriented tree one can test for totally symmetric idempotent polymorphisms of all positive arities by checking arity two. Here a \emph{polymorphism} of a digraph is an operation on its vertices that takes tuples of arcs to arcs, acting on tails and heads separately. It is \emph{idempotent} if it fixes constant tuples and \emph{totally symmetric} if its value depends only on the set of entries. For example, the triples $(x,x,y)$ and $(x,y,y)$ give the same value.

\begin{theorem}[Finite oriented trees]\label{thm:main}
Let $T$ be a finite tree with each edge oriented in one direction. Suppose $T$ admits a binary polymorphism $f$ with $f(x,y)=f(y,x)$ and $f(x,x)=x$. There is a map $g$ from the nonempty subsets of $V(T)$ to $V(T)$ with $g(\{x\})=x$ such that for every $n\ge1$ the operation
\[
 (x_1,\ldots,x_n)\longmapsto g(\{x_1,\ldots,x_n\})
\]
is a polymorphism of $T$.
\end{theorem}

The 2011 Toronto workshop list~\cite{Toronto} asks this question as Problem 19 in Maróti's copy and Problem 20 in Barto's. It credits Barto, Bulín, Kozik, Maróti and Niven for special triads and polyads. A polyad has at most one vertex of degree above two. In a special polyad each arm consists of one path or two joined at their tops, subject to height and orientation conditions. A special triad has three two-path arms. Barto and Bulín~\cite[proof of Theorem~3.2(ii)]{BB} prove the implication for special polyads.

In computations through 19 vertices, Bodirsky, Bulín, Starke and Wernthaler~\cite{BBSW} found totally symmetric polymorphisms of every positive arity except on one 19-vertex tree, called~C. It has a majority polymorphism (a ternary operation returning any repeated input) but no commutative idempotent binary polymorphism.

For $g(S)$ we choose from the list of vertices generated by $S$ under $f$. These choices must preserve arcs between sets of tails and heads. To rule out a minimal unsolvable system, we shrink all lists together using blocks preserved by return walks (Step~\ref{step:return}). Different choices along a walk may follow different branches. We adapt Bulín's argument to root a tree of boundary classes where depths are fixed across choices, so we can fold backtracks and record branch choices by jumps (Step~\ref{step:fold}).

Section~\ref{sec:verify} compares the proofs in print and Lean and describes the example checks.

\section{Lists and levels}
Fix $T,f$ as in Theorem~\ref{thm:main}. Call $f(x,y)$ the \emph{product} of $x,y$ and take products of tuples coordinatewise. A set is \emph{closed} if it contains all products of its members.

A \emph{list system} assigns each variable $v$ in a finite digraph a nonempty closed list $L(v)\subseteq V(T)$. For each arc $v\to w$, require the arcs from $L(v)$ to $L(w)$ to be \emph{subdirect}, meaning that every value on either side has a \emph{support}, a neighbor across such an arc. We seek a homomorphism to $T$ choosing each variable's value from its list. Variable walks lift from either end by choosing supports, traversing arcs either way. Repeated visits may use different values.

Assign integer levels in $T$ increasing by one along arcs, using unique paths. A step's \emph{sign} is its level change, $+1$ or $-1$. A \emph{band} $[\lo,h]$ consists of levels $\lo$ through $h$ and has height $h-\lo$. Components ignore directions. In a component $K$ meeting both extremes, $\lo<h$, call the vertices there the bottom and top.

\subsection{Synchronization and boundary closure}\label{step:sync}
\emph{Any finite nonempty family of bottom-to-top walks in $K$ can be synchronized by backtracking to match levels. Each extreme is closed.}
\begin{proof}
For two walks form a graph on index pairs at equal levels. Join pairs when both indices change by one. At two interior indices the degree is $0,2$ or $4$, counting moves of matching sign. At one endpoint and one interior index it is two, since all moves at the bottom go up and all at the top go down. Thus only the initial and final pairs have odd degree and they lie in one component. A simple path joining them synchronizes the walks without introducing intermediate extreme visits if neither had any. Iterate for a finite family.

Pairing a bottom-to-bottom walk avoiding the top with a bottom-to-top walk instead gives odd pairs at the ends of the first and the start of the second. The second therefore accompanies the first and returns to its start. A constant first walk needs no steps. The dual holds at the top.

Synchronize walks from two bottom vertices to a common top vertex and multiply pointwise. The product ends there by idempotence and follows the same signs by arc preservation, so lies in $K$ and starts at the bottom. Reverse the roles for the top.
\end{proof}

\subsection{Reduction to strong lists}\label{step:reduce}
Call a nonempty closed set $A$ \emph{strong} if the moves $x\mapsto f(x,a)$, $a\in A$, make $A$ strongly connected.

\emph{In an unsolvable system minimizing $\sum_v |L(v)|$, the variables are connected and their lists are strong, nonsingleton and each confined to one level in a common band component.}
\begin{proof}
Disconnected components could be solved separately. Least list levels increase by one along arcs, excluding loops. A singleton variable could thus be deleted and restored by subdirectness.

Each move graph has a unique sink component since two sinks would share the product of their representatives by commutativity. Under a surjection preserving products the sink maps onto the sink, since its image is strongly connected and stable under every move. Thus the sink of each closed arc relation projects onto both list sinks. Restricting all lists to their sinks preserves subdirectness, so minimality forces strength. Likewise a finite closed tuple family projecting onto a strong set has a strong subfamily projecting onto it. Iterate sink restriction until stable, since restricting the allowed factors can break strong connectivity.

Give each variable its list's least level. Let $\lo,h$ be the extreme variable levels, distinct since there is an arc. Choose a component $K$ of $[\lo,h]$ containing a value at level $\lo$ of a bottom variable. Keep values in $K$ at each variable's level. Lifting from the chosen value reaches every variable, so $K$ reaches $h$ and no list empties. All supports of retained values remain. Lift two retained values along the same walk to the bottom. Their product ends at the bottom by Step~\ref{step:sync}, hence starts at a retained value. This proves closure, so minimality precludes any deletion.
\end{proof}

\section{The tree of boundary classes}
In a band component $K$ meeting both extremes, $\lo<h$, partition the bottom by connectivity avoiding the top, and dually the top. These equivalences respect $f$. Indeed, varying one bottom argument along a connecting walk, synchronize it with a walk from the other argument toward the top and back by Step~\ref{step:sync}. The product starts at the bottom and avoids the top, connecting the outputs. Vary the other argument likewise.

Join opposite classes by a \emph{crossing}, a walk between them without intermediate extreme visits, taking one edge per incident pair. Synchronizing two crossings shows that the induced products preserve incidence. This bipartite graph $H$ is a tree. At height one it is $K$. Otherwise contract each strict interior component $U$ to a vertex. Split each such vertex touching both extremes into two adjacent vertices separating bottom and top attachments. Contract all edges except those inserted. These operations preserve treeness and leave the boundary classes. Thus each edge determines the $U$ used by its crossings.

\subsection{Depth of a list}\label{step:depth}
\emph{We can root $H$ so that each strong list on either extreme projects to a single depth.}
\begin{proof}
Following Bulín's root argument~\cite[Lemma~5.6]{Bulin}, we seek $o$ with $f(o,y)=o$ whenever $y$ is two edges away. Mark $a$ toward its neighbor $b$ if some neighbor $c$ of $b$ satisfies $f(a,c)\ne a$. A reverse mark witnessed by a neighbor $d$ of $a$ with $f(b,d)\ne b$ would give the cycle
\[
 a,\ b,\ f(a,c),\ f(b,d),\ a
\]
by incidence preservation, idempotence and commutativity. The marks distinguish vertices on each side, contradicting acyclicity. With fewer edges than vertices, some $o$ has no outgoing mark, as required.

Root at $o$. By backtracking, the set $R_i$ reachable from $o$ in $i$ steps consists of vertices of depth at most $i$ and of its parity. Pair such a walk with the last $i$ steps of one of length $i+2$ from $o$. Their product starts at $o$ since the longer walk is then at distance zero or two. Thus $f(R_i,R_{i+2})\subseteq R_i$. Projecting moves preserves strong connectivity. If a projected strong list has maximum depth $i+2$, moves from members in $R_i$ cannot reach that maximum. Hence there are no such members. Parity suffices for maxima zero or one.
\end{proof}

\section{Walks of lists}
In any component $K$ of $[\lo,h]$, the \emph{graph of lists} has as vertices the strong lists of size at least two confined to one level in $K$. An ordinary step between lists on consecutive levels relates all adjacent pairs if this relation is subdirect. Above a fork we also want to remember the branch while forgetting the leaf.

A \emph{jump} tagged $[a,b]\subseteq[\lo,h]$, $a<b$, joins lists both at $a$ or both at $b$ meeting exactly the same components of $[a,b]$, at least two, each reaching both ends of the tag. It relates values in the same component. Allow loops, parallel steps and reversals. A lift chooses related values across each step. By subdirectness any value at any position extends to a lift.

Step relations are closed. For a jump at $a$, connect each of two related pairs within its component via level $b$. Synchronize outward and return walks separately by Step~\ref{step:sync}. The product starts at $a$ by list closure, hence stays in the band and connects the products. At $b$ reverse levels. Thus the endpoint pairs realized by lifts of any walk also form a closed relation.

\subsection{Moving jumps}\label{step:jump}
\emph{A jump can move to its tag's opposite end via ordinary steps there and back, retaining every endpoint pair.}
\begin{proof}
Suppose the jump starts at level $a$. Synchronize walks within the tag from all values of the first list $A$ to level $b$. All walks with those signs starting in $A$ form a closed family projecting onto $A$, since the starting level determines the rest. Take a strong subfamily still projecting onto $A$ by Step~\ref{step:reduce}. Each position projects to a strong list meeting exactly the original components, so has at least two values. Consecutive lists support each other. Repeat independently for the second list and join the terminal lists by a jump. Each old pair can follow its two walks since their ends share a component. Reverse levels for a jump at $b$.
\end{proof}

No jump has tag $[\lo,h]$, since it must meet two components and we work in one $K$. Thus we can \emph{normalize} a walk by moving every jump whose tag touches an extreme to that extreme, once per jump.

\section{Folding a walk}\label{sec:fold}
Let $K$ be a component meeting both extremes of $[\lo,h]$, $\lo<h$. After deleting the top, let $C$ be a remaining component meeting the bottom.

\subsection{Removing one extreme}\label{step:fold}
\emph{Any walk of lists in $K$ with both end lists in $C$ admits a replacement in $C$ for $[\lo,h-1]$ preserving its end lists and retaining every endpoint pair. Dually we may delete the bottom.}
\begin{proof}
Induct on height for both assertions. At height one $C$ is a singleton, precluding end lists. Normalize by Step~\ref{step:jump}. Mark extreme visits and add a formal bottom mark at each end for the class of $C$. Group successive marks on the same side into runs.

Each lift gives a closed walk in $H$ with one vertex per run. Between successive marks on the same side it avoids the opposite extreme even when jumps expand to paths within their tags. Between opposite actual marks all intervening tags are strictly interior, giving a crossing. If the first visit is at the top, prepend a path in $C$ from the bottom to the initial value, starting at its last bottom visit. A first visit at the bottom already belongs to the class of $C$. Treat the final mark in reverse.

Step~\ref{step:depth} and the formal marks fix each run's depth across lifts. If the walk visits the top, we can choose three successive runs where every lift retraces an edge. At a local depth maximum both neighbors are the unique parent. Without such a maximum, depths decrease then increase. The paths toward the root from the identical ends coincide, so use the turn at the minimum.

For these runs of sides $X,Y,X$, take as outer marks the last of the first and first of the third, using walk endpoints for formal marks. The middle marks are actual visits. In each lift the two crossings share an interior component $U$ by the edge description in Section~3. The positions immediately before and after the middle run lie in $U$, joined to the middle visits by ordinary steps since jumps preserve level. At an isolated formal mark the endpoint itself is interior.

\emph{If $U$ varies}, the two neighboring lists meet exactly the same components by extendibility. Each such component meets levels $\lo+1$ and $h-1$ by the crossing. For height above two, replace the intervening portion by a jump tagged $[\lo+1,h-1]$. At height two each $U$ is a singleton, so the neighboring values coincide in every lift and the lists agree. Identify the positions.

\emph{If $U$ is fixed}, trim each actual outer mark from the portion between the outer marks, keeping formal endpoints. Both new end lists lie in $U$ by extendibility. The trimmed walk avoids $X$ even in its tags by normalization. Expanding jumps shows it lies in one component after deleting $X$, since every lift starts in $U$. This component meets $Y$ and the level next to $X$. Deleting $Y$ leaves $U$ as a component meeting that latter level. Apply induction to erase $Y$ from the trimmed walk and restore the trimmed ordinary steps.

In both cases splice lifts at retained values. The replacement interior avoids both extremes even in its tags, so normalization persists and two changes of side disappear. Eventually no top visit or tag remains. Expanding jumps then keeps every lift in $C$.
\end{proof}

\section{Return walks and simultaneous restriction}\label{sec:return}
\subsection{Blocks preserved by returns}\label{step:return}
\emph{In any band component, each vertex $A$ of the graph of lists admits a partition into at least two nonempty closed blocks. Every lift of a walk returning to $A$ ends in its starting block.}
\begin{proof}
One such partition at $B$ suffices per connected component of lists. Label each value by the block reached along any lift to $B$. Reversing one lift and appending another proves independence of choices. Backward lifting gives every label. Fibers are closed by multiplying lifts along a fixed path. Related values have equal labels since we can prepend their step. Thus these fibers give the desired partitions.

Induct on band height. Height zero has singleton components, hence no lists. Fix a connected component of lists with extreme levels $m,M$. Every tag lies in $[m,M]$ by Step~\ref{step:jump}, which makes either end reachable. If $m=M$ there are no steps, so use singleton blocks.

For a proper subinterval $[m,M]$, choose a list at $m$. Every component of this smaller band meeting it reaches $M$, by lifting to a list there and expanding jumps. If several occur, their intersections with the list are closed by Step~\ref{step:sync} and lifts stay within components. If only one occurs, it contains all reachable lists by backward lifting. Apply induction there.

Otherwise both extremes occur. Choose an extreme list $B$ of least projected depth in $H$ by Step~\ref{step:depth}. If it meets several classes, their intersections with $B$ are closed by idempotence since the equivalence respects $f$. Normalize a return at $B$ and project its extreme visits in runs as in Step~\ref{step:fold}. All visited lists remain reachable. A walk between distinct vertices of equal depth must go shallower, contradicting minimality. Normalization retains the original endpoint pairs.

If $B$ lies in one class, say at the bottom, it lies in one component after deleting the top. Induction gives a partition there. Step~\ref{step:fold} carries every return into that component retaining its endpoint pairs, so the partition works. The top case is dual.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
In a minimal unsolvable system every constraint gives an ordinary step by Step~\ref{step:reduce}. Keep one common label from Step~\ref{step:return} throughout. Each list remains nonempty and closed and every support of a retained value remains. This contradicts minimality, so every list system has a solution.

Use all nonempty vertex sets as variables, putting $S\to D$ when the arcs from $S$ to $D$ are subdirect. Use their closures under $f$ as lists. For any expression built with $f$ from elements of $S$, replace each input by a support in $D$. Arc preservation gives an arc between the outputs. Starting in $D$ works in reverse, proving subdirectness. A solution $g$ fixes singletons by idempotence. Every nonempty tuple of arcs gives an arc between its sets of tails and heads, so applying $g$ preserves arcs in every positive arity.
\end{proof}

\section{Verification and reproducibility}\label{sec:verify}
Lean proves Theorem~\ref{thm:main} directly. The declaration \texttt{Toronto.main} assumes a finite type $V$, a simple tree on $V$ and an asymmetric arc relation whose union with its converse is adjacency. Thus each edge has exactly one direction. The binary operation is commutative, idempotent and preserves arcs. The conclusion gives a map on nonempty subsets of $V$ fixing singletons. For every $n>0$, applying it to the range of a tuple indexed by $0,\ldots,n-1$ preserves pointwise arcs, fixes constants and agrees on tuples of equal range. The map is chosen before $n$. The proof uses \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

Steps~\ref{step:jump} and~\ref{step:fold} retain all endpoint pairs in one replacement walk. Lean allows a different walk for each pair. In place of Step~\ref{step:return}, Lean finds one nonempty proper closed subset invariant under returns. Membership transfers just like a block label, so the complement need not be closed.

The \href{https://github.com/6/clank-lab/tree/oriented-tree-symmetry-v1/results/oriented-tree-symmetry}{versioned materials} include replay instructions and Python tests of the printed constructions on finite examples. They compose step relations, retaining maximal relations since composition preserves inclusion.


\begin{thebibliography}{9}
\bibitem{BB} L. Barto and J. Bulín.
\href{https://doi.org/10.1142/S0218196713500215}{CSP dichotomy for special polyads}.
\emph{Internat. J. Algebra Comput.} \textbf{23} (2013), 1151--1174.
\bibitem{BBSW} M. Bodirsky, J. Bulín, F. Starke and M. Wernthaler.
\href{https://doi.org/10.1007/s10601-023-09341-8}{The smallest hard trees}.
\emph{Constraints} \textbf{28} (2023), 105--137.
\bibitem{Bulin} J. Bulín.
\href{https://doi.org/10.1016/j.ejc.2017.10.001}{On the complexity of $H$-coloring for special oriented trees}.
\emph{European J. Combin.} \textbf{69} (2018), 54--75.
\href{https://arxiv.org/abs/1407.1779}{arXiv:1407.1779}.
\bibitem{Toronto} \emph{Open Problems from the Workshop on Algebra and CSPs},
Fields Institute, Toronto, 2011.
\href{https://www.math.u-szeged.hu/~mmaroti/pdf/open/2011\%20Toronto.pdf}{Maróti's copy, Problem 19}
and \href{https://www.karlin.mff.cuni.cz/~barto/Articles/fields-2011-problems.pdf}{Barto's copy, Problem 20}.
\end{thebibliography}
\end{document}